\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Conformal dimensions of random grid trees},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Random fractals, conformal dimension, combinatorial modulus, quasi-Assouad dimension}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Conformal dimensions of random grid trees]{Conformal dimensions of random grid trees}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    {\scriptsize Y.\,Peng: \url{https://orcid.org/0009-0005-6237-0079}\quad H.\,Tang: \url{https://orcid.org/0009-0005-6434-6734}\quad Z.\,Zheng: \url{https://orcid.org/0009-0002-0864-5009}\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\E}{\mathbb E}
\newcommand{\CB}{\operatorname{Cdim}_{\mathrm B}}
\newcommand{\CQ}{\operatorname{Cdim}_{\mathrm{qA}}}
\newcommand{\Qdim}{\dim_{\mathrm{qA}}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\CH}{\operatorname{Cdim}_{\mathrm H}}
\newcommand{\CP}{\operatorname{Cdim}_{\mathrm P}}
\newcommand{\CA}{\operatorname{Cdim}_{\mathrm A}}
\begin{document}
\begin{abstract}
For Mandelbrot fractal percolation conditioned on survival, the conformal Hausdorff, packing, upper box and quasi-Assouad dimensions coincide almost surely. The same conclusion holds for independent identically distributed nonempty digit choices, and the common constant is the critical exponent of exponentially decaying expected finite-window combinatorial moduli, with a finite-scale certificate for each strict upper bound.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Conformal dimension measures the extent to which a metric space can be compressed by quasisymmetric changes of metric while retaining its relative-distance geometry. A basic problem is whether minimization of different classical dimensions over the same conformal gauge gives the same numerical invariant. The deterministic theory has connected many such questions to a critical exponent of discrete moduli \cite{Carrasco,Murugan,EB}; in particular, the work of Carrasco Piaggio concerns the Ahlfors regular conformal gauge, which is a distinct restriction from the unrestricted metric images used here. For random fractals, the variation of local configurations creates an additional difficulty: a finite pattern that occurs in one block may occur very differently in another, even when the probabilities at different parent cubes are identical. The aim of this paper is to identify a common conformal dimension for these random grid trees and a criterion that can be tested using the law of finitely many grid windows.

Let $n\ge1$ and let $M\ge2$ be an integer. Subdivide the unit cube into $M^n$ closed grid cubes of side $1/M$, and choose a nonempty subset of these cubes according to a fixed probability distribution on subsets of $\{0,\ldots,M-1\}^n$. In each chosen cube repeat the same subdivision and choose according to the same distribution, with independent choices at distinct parent cubes. Let $F$ be the decreasing limit of the chosen cube unions. The choices of siblings may be correlated; only the choices at different parents are required to be independent. Throughout we use the maximum-norm metric on the original cubes, which is bi-Lipschitz equivalent to the Euclidean metric.

For a metric dimension $D$, write $\operatorname{Cdim}_{D}F$ for its infimum among all quasisymmetric metric images of $F$. In particular $\CH$, $\CP$, $\CB$ and $\CQ$ denote the conformal Hausdorff, packing, upper box and quasi-Assouad dimensions. We use the upper-spectrum convention for quasi-Assouad dimension: for every $\alpha>0$ one considers the covering inequalities
\[
 N_r(B(x,R)\cap X)\le C_\alpha (R/r)^s\quad
 (0<r\le R^{1+\alpha}<R\le1)
\]
and takes the limiting exponent as $\alpha\downarrow0$. A quasisymmetric map onto its image satisfies the ratio inequality $d_Y(f(x),f(y))/d_Y(f(x),f(z))\le\eta(d_X(x,y)/d_X(x,z))$ for all distinct triples and a control homeomorphism $\eta$ of $[0,\infty)$.

Fraser and Tyson \cite[Question 8.4]{FT} ask whether the conformal box and Hausdorff dimensions of Mandelbrot percolation are almost surely equal. Rossi and Suomala \cite{RS} have established the strict decrease and almost-sure constancy of the conformal Hausdorff dimension, and Fraser and Tyson discuss vanishing in the range of subunit original dimension. The positive-dimensional comparison needs a way of transferring Hausdorff estimates in a quasisymmetric image to a fixed-scale modulus at arbitrary locations in a random tree. Discrete modulus and conformal metric methods of Carrasco Piaggio \cite{Carrasco}, Murugan \cite[Theorem 1.2]{Murugan} and Eriksson-Bique \cite[Theorem 1.6]{EB} give important deterministic precedents. In particular the latter works with quasiself-similar compact connected locally connected spaces. We control the expected combinatorial modulus across a finite family of admissible grid windows.

The distinction between deterministic and random constructions is substantive: the independent choices at different parent cubes allow probabilistic averaging, but their sibling distributions need not factor, and a pointwise uniform estimate at every location is too restrictive for this approach. Our criterion uses expectation over the entire finite family of permitted patterns. This leads to the simultaneous conformal dimension comparison and a quantitative criterion for the strict upper bound on the common value, as developed below.

\begin{theorem}\label{main}
For the independent nonempty grid model above, there is a deterministic constant $c$ such that almost surely
\[
 \CH F=\CP F=\CB F=\CQ F=c.
\]
The conformal infima of the intermediate dimensions and every fixed regularized Assouad spectrum coincide with $c$ as well. For every $s>c$ a single quasisymmetric image can be chosen with all these dimension values smaller than $s$.
\end{theorem}

This includes Mandelbrot percolation with subdivision $M$ and independent retention probability $M^{-n}<p_0<1$, conditioned on nonextinction. Indeed, let $\tau_0>0$ be the nonextinction probability and retain only children with infinite surviving descendant trees. Each child, prior to conditioning at a parent, is live with probability $p_0\tau_0$, independently of its siblings. A live parent is exactly one with at least one live child; conditional on the child set, the descendant trees are independent with the same conditioned law. Finite-depth induction gives the independent nonempty-subset model. Removing dead nodes leaves the original limit unchanged: through any point of the limit the finite branching tree has an infinite retained address, also at cube boundaries.

Theorem~\ref{critical} identifies the common constant $c$ as the critical exponent of expected finite-window combinatorial moduli: for $p>c$ these expectations decay exponentially, while for $0<p\le c$ they admit a uniform positive lower bound. A single strict inequality at a finite scale certifies $c<p$. The proof is organized as follows. Section~\ref{sec:windows} introduces admissible windows, their moduli and the zero--one law. Section~\ref{sec:haus} controls their normalized high moments and transfers variable-scale Hausdorff covers to the fixed fine grid. Sections~\ref{sec:scales}--\ref{sec:metric} construct a metric from a single small expected modulus and control its all-ball covering numbers. Section~\ref{sec:equiv} gives exponential decay and further consequences, including deterministic digit sets (Corollary~\ref{cor:deterministic}) and a random example with strictly positive common value (Proposition~\ref{prop:positive-dim}).

\section{The finite-window moduli}\label{sec:windows}
If the law selects exactly one child almost surely, $F$ is a singleton and its conformal dimensions are zero. In the other cases let $Z$ be the number of selected children; then $Z\ge1$ and $\Prob(Z>1)>0$.

\subsection{Constancy and measurability}
We first establish that $\CH F$ has a deterministic almost-sure value. For a threshold $a$, the event $\CH F<a$ is hereditary under inclusion, since restricting a candidate quasisymmetric image preserves the control and cannot increase Hausdorff dimension. Conditional on the selected children at the root, their rescaled limit sets are independent copies of $F$. If $u$ denotes the probability of the event, this implies
$u\le\mathbb Eu^Z$. For $0<u<1$ the right side is strictly smaller than $u$, since $Z\ge1$ and is greater than one with positive probability. Thus every rational sublevel has probability zero or one, and the conformal Hausdorff dimension is a constant $c$ almost surely.

Since the conformal infimum ranges over arbitrary metric images, we first verify universal measurability of the sublevel events. Each finite cube union is a random compact set, and their Hausdorff limit is $F$: every retained cube contains a limiting point and its side tends to zero. The hyperspace $\mathcal K([0,1]^n)$ of nonempty compact sets with its Hausdorff distance is a compact metric space. Pull back any quasisymmetric image metric of a compact $K$ to $K^2$; it is continuous, hence extends by Tietze's theorem to a continuous real function on $([0,1]^n)^2$. Conversely a continuous function whose restriction to $K^2$ is a metric satisfying a quasisymmetric ratio inequality gives such an image. The candidate metrics and control functions are encoded in the Polish spaces of continuous functions on this compact square and on $[0,\infty)$ with the locally uniform topology.

The conditions of nonnegativity, symmetry, vanishing on the diagonal, the triangle inequality, and positive distances between distinct points are Borel: first test the conditions of weak inequality by extrema over finite powers of $K$, and test strict separation by positive minima over pairs with original distance at least $1/j$. Quasisymmetry is expressible by the weak inequalities with original denominators bounded below by $1/j$, for every integer $j$, and the control-function conditions by rational tests for monotonicity, strict increase, the value at zero and unboundedness. Each condition of this type is Borel because limiting points in compact finite powers of the ambient cube can be taken along a subsequence and the functions vary continuously in their respective topologies.

The condition $\dim_H(K,\rho)<a$ is Borel in these variables. It is equivalent to the existence of a positive rational $s<a$ with zero $s$-dimensional Hausdorff measure. The latter is expressible by countably many finite-cover tests: use finite unions of original open rational balls as cover elements, contained in corresponding finite unions of closed rational balls, and require those enlarged elements intersected with $K$ to have prescribed new-metric diameter upper bounds with arbitrarily small maximum and sum of $s$-powers. The condition that finitely many prescribed open sets cover $K$ is open in the hyperspace. The diameter of $K$ intersected with each prescribed closed set has Borel upper sublevels, by compactness of the point variables and continuity of the candidate metric. Taking rational diameter upper bounds gives a countable test. To see that this tests exactly the Hausdorff condition, first enlarge any sufficiently fine cover by small relative open neighborhoods in $\rho$ so that the diameter increase has arbitrarily small summable $s$-cost. Compactness gives a finite subcover. Each relative open set in this subcover is open in the original topology; refine it by finitely many original rational open balls whose closures meet $K$ only in that set. Group the finitely many refined balls according to the parent cover set. This retains the diameter and sum bounds. The converse follows because these are actual covers.

The existence of a candidate metric with the given strict Hausdorff sublevel is thus the projection of a Borel set in a product of Polish spaces. Such analytic sets are universally measurable \cite{Kechris}. Consequently the zero--one argument applies to the completed probability law of the random compact set.

\subsection{Admissible patterns}
We use the full aligned $M$-adic grid, placing independent choices at every potential node, even those not retained. At a fixed level, the window about a grid cube consists of that cube and the cubes whose lattice-index difference from it is at most one in the maximum norm; it has $3^n$ potential root cubes. Identify these indices relative to the window center with $\{-1,0,1\}^n$.

Let $\mathscr S$ be the family of nonempty subsets $S$ of this index set which, upon translating to a window at some actual finite level of the original tree, can be simultaneously present with positive probability. We do not require the center to be retained or prohibit the presence of additional cubes. The family is downward closed among nonempty subsets and finite. For each $S$, place independent copies of the original limiting set in its corresponding unit cubes, and denote the union by $G_S$. All these copies for all $S$ are generated using the same preassigned independent inputs at potential nodes. Then
\begin{equation}\label{windowhaus}
 \CH G_S\le c\qquad\text{almost surely}.
\end{equation}
Indeed choose a finite event of positive probability at which at least the cubes in a translated copy of $S$ have been retained. Conditional on this event, their descendant copies have exactly the independent law just described, and their union is a translated, rescaled subset of the full limiting set. Since the full set has conformal Hausdorff dimension $c$ almost surely, monotonicity gives \eqref{windowhaus} under that conditional law, hence under the independent copy law. 

The family $\mathscr S$ is also closed under taking actual local descendant patterns. For any finite selection sequence with positive probability realizing a given root pattern, the additional finitely many descendant choices from the support of their laws have positive joint probability. Since $\mathscr S$ is downward closed, their simultaneously present cubes in any smaller window constitute an admissible pattern whenever nonempty. As the subset choice distribution has finite support, every realized finite selection lies in that support almost surely, simultaneously for the countable potential nodes.

For a finite algorithm to list $\mathscr S$, start from a single cube and include all window-relative positions of this singleton. At each step take each previously listed pattern, choose supported child sets in its parent cubes, restrict the resulting cubes to any child window meeting these descendants, and include all its translated nonempty subpatterns. A child window has parents whose indices span at most one in every coordinate, so these parents lie in one parent window. Induction on the actual level therefore shows that every admissible pattern is generated by the procedure. Conversely any generated pattern is possible by the preceding positive-probability argument. There are at most $2^{3^n}-1$ nonempty patterns, so this iteration terminates with the complete family.

\subsection{Definition of the modulus and the finite criterion}
Set $\delta=1/8$ and fix a cost exponent $p>0$ (distinct in role from the retention probability $p_0$). For a given pattern $S$, consider all its retained cubes at depth $k$ within its unit-root window, with sides $M^{-k}$. Say two such cubes are adjacent when the maximum-norm distance between their centers is at most $M^{-k}$. A chain is a finite sequence of these cubes with each successive pair adjacent; repetitions are allowed and weights are counted with multiplicity. The test chains are those whose center-set diameter is at least $\delta$. A nonnegative weight $u$ on the cubes is called admissible if its sum along every test chain is at least one. Define the cost $\sum u^p$ and its minimum $X_{k,S}$ among admissible weights. If there is no test chain, set the minimum to zero. We may limit all weights to $[0,1]$ by truncation, since a chain through a weight originally greater than one then still has cost at least one. Test chains reduce to finitely many simple ones by selecting two far vertices and erasing loops in the intervening subchain, so the admissible set is compact and the minimum attained.

On the common preassigned window inputs define
\[
 X_k=\max_{S\in\mathscr S}X_{k,S},\qquad A_k(p)=\mathbb EX_k.
\]
For a window centered at a level-$l$ grid cube $Q$, use the same construction after rescaling its parent side to one and write $X_k(Q)$ for the local random variable. Its law is that of $X_k$, and it uses only the future inputs in that window, irrespective of whether those roots are actually retained. A fixed $k$ involves finitely many random inputs and finitely many possible resulting patterns. In particular $A_k(p)$ is continuous for $p>0$: the minima of $\sum u^p$ on each compact admissible set depend continuously on $p$ by uniform continuity of $(u,p)\mapsto u^p$ for $0\le u\le1$ and $p$ bounded away from zero. Taking finitely many maxima and a finite expectation preserves continuity.

\begin{theorem}[Critical exponent and finite certificate]\label{critical}
Let $c$ be the almost-sure value of $\CH F$. For $p>0$, the following are equivalent:
\begin{enumerate}
\item $p>c$;
\item $A_k(p)\to0$ as $k\to\infty$;
\item some finite $k$ passes the strict test below.
\end{enumerate}
With $T=64$, $b=M^k$, $\tau=b^{-(n+1)/p}$ and
\[
 J_{n,p}=\sum_{z\in\mathbb Z^n}2^{-p\lfloor\|z\|_\infty/2\rfloor},
\]
the test is
\begin{equation}\label{certificate}
 \begin{gathered}
 b>8T,\qquad 2^{-\lfloor b/2\rfloor}<\tau<1/T,\\
 2^p3^n J_{n,p}
 \left[b^{-1}+2^p3^n|\mathscr S|\big(1+(2T+1)^n\big)A_k(p)\right]<1 .
 \end{gathered}
\end{equation}
For $p>c$ the sequence $A_k(p)$ decays exponentially. For $0<p\le c$ it has a positive lower bound independent of $k\ge1$.
\end{theorem}
The series $J_{n,p}$ converges since the number of lattice points with maximum norm at most $m$ is $(2m+1)^n$ and the summands decay exponentially; it converges locally uniformly on $p>0$. Thus passing \eqref{certificate} at any single finite scale $k$ certifies the strict upper bound $c<p$.

\section{From Hausdorff covers to expected moduli}\label{sec:haus}
Fix $p>c$ throughout and write $A_k=A_k(p)$. At depth zero $X_{0,S}$ is the same modulus on the retained unit cubes of the window itself, so $0\le X_{0,S}\le3^n$ by assigning unit weight to each cube. Set $X_0=\max_{S\in\mathscr S}X_{0,S}$, $A_0=\E X_0$ and $D_N=\max(1,A_0,\ldots,A_N)$.

\subsection{Normalized moments and simultaneous local bounds}
For every sufficiently large integer $q$ we claim
\begin{equation}\label{normmom}
 \sup_{N\ge1}\max_{k\le N}\E(X_k/D_N)^q<\infty.
\end{equation}
Fix $t$ and write $B=M^t$. For $B$ sufficiently large, every chain of fine cubes with center diameter at least $\delta$ visits at least $\delta B/2$ distinct coarse cubes of side $B^{-1}$. Indeed a coordinate realizing the diameter spans at least $\delta$, and the index span of its coarse cubes is at least $\delta B-1$. Successive fine cubes have adjacent or equal coarse indices. From a visited fine center in any such coarse cube $Q$, one direction of the chain reaches a center at distance at least $\delta/2$. The first part of that direction reaching distance $\delta/B$ stays in the threefold window of $Q$: its step length is at most $1/(2B)$, and the central coarse cube has distance one coarse side from the boundary of its window. After rescaling, this part is one of the local test chains. Its local pattern belongs to $\mathscr S$.

Sum the local minimizing weights, extended by zero, over the coarse cubes in the original window and divide by $\delta B/2$. The preceding argument proves admissibility. Each fine cube lies in at most $3^n$ of these windows (indices use its unique grid ancestry). For $m$ nonnegative terms, the inequality $(\sum a_i)^p\le m^{\max(p-1,0)}\sum a_i^p$ follows from convexity when $p\ge1$ and subadditivity when $p\le1$. Thus, uniformly in every root pattern and every $l\ge1$,
\begin{equation}\label{decomp}
 X_{t+l}\le C B^{-p}\sum_Q X_l(Q),
\end{equation}
with at most $(3B)^n$ coarse cubes $Q$ and $C=C(p,n)$.

Choose $q\ge2$ with $pq>n$ and let $L_N=\max(1,\max_{k\le N}\E(X_k/D_N)^q)$. Expand the $q$-th power on the right of \eqref{decomp} and join two positions of an ordered $q$-tuple whose coarse indices have distance at most two. Connected tuples number at most $C_{q,n} B^n$: once the first index is fixed, every other lies within distance $2(q-1)$. H\"older bounds each normalized product in such tuples by $L_N$. For a disconnected tuple the components use disjoint sets of random inputs, so their products are jointly independent. In a component of size $j<q$, H\"older bounds the normalized product by the $j$-th moment; interpolation between the first moment (at most one) and the $q$-th moment gives $L_N^{(j-1)/(q-1)}$. If there are $a\ge2$ components, their combined bound is $L_N^{(q-a)/(q-1)}$. It follows for $t+l\le N$ that
\[
 \E(X_{t+l}/D_N)^q\le C_{q,p,n} B^{n-pq}L_N
       +C_{q,p,n,B}L_N^{(q-2)/(q-1)}.
\]
Choose $t$ large enough that the first coefficient is smaller than $1/2$. The depths $0,\ldots,t$ have a fixed bound by their finite grid cardinalities and $D_N\ge1$. If $L_N$ is larger than this bound, it is attained at a depth to which the displayed inequality applies. Dividing by $L_N$ and using $(q-2)/(q-1)<1$ bounds it independently of $N$. This proves \eqref{normmom}.

Given $0<\xi<1$, for each integer $j\ge1$ select a large integer $q$ with $pq>n$ and $q/j>n$. The bound \eqref{normmom}, Markov's inequality and the count of level-$l$ windows imply that the probability of some failure of
\begin{equation}\label{sim}
 X_{N-l}(Q)\le K_j M^{l/j}D_N
 \quad (0\le l\le N)
\end{equation}
in the original window is at most $C_q K_j^{-q}\sum_{l\ge0} M^{(n-q/j)l}$. Choose $K_j$ so this is at most $\xi 2^{-j}$. Taking the intersection over $j$ gives, for every $N$, an event $\Omega_N$ with probability at least $1-\xi$ on which \eqref{sim} holds for every $j$ and every relevant window. 

\subsection{Variable-scale covers in a single metric image}
Fix a sample satisfying \eqref{windowhaus} for every $S$ and fix one pattern. Write $G=G_S$ and take a quasisymmetric metric $\rho$ on $G$ with $\dim_H(G,\rho)<p'<p$, using the original distance $d$. Let $K$ be the union of compact connected subsets of $G$ of original diameter at least $\delta/2$. This is compact: sequences of these connected compact subsets have Hausdorff-convergent subsequences, whose limits are still connected, have the diameter bound and contain the limit of any chosen points in them. If $K$ is empty, sufficiently fine test chains cannot exist. Otherwise every fixed original open neighborhood of $K$ contains all centers of every sufficiently fine test chain. In fact a counterexample would give a sequence of such chains, one center outside the neighborhood in each, and a subsequential Hausdorff limit of their center sets. The limit lies in $G$ since the fine cubes each contain a limit point and their sizes tend to zero. It is connected since the chain steps tend to zero: a separation of the limit into two compact pieces with positive gap would prevent sufficiently fine chains near it from meeting both. It has diameter at least $\delta$ and contains a point outside the neighborhood. This contradicts the definition of $K$.

For each $x\in K$ the continuum containing it has a point at distance at least $\delta/4$, and hence points at all intermediate distances by continuity. Choose $0<\lambda<1$ with $\eta(\lambda)<1/2$ and points at distances $(\delta/4)\lambda^i$ from $x$ on this continuum. Successive image distances are at most half their predecessors by quasisymmetry; the initial image distance is at most $\diam_\rho G$. Comparing to the two consecutive radii bracketing a given $d(x,y)$ gives constants $\beta>0$, $C<\infty$ such that
\begin{equation}\label{holder}
 \rho(x,y)\le C d(x,y)^\beta\qquad (x\in K,\ y\in G).
\end{equation}
For example $\beta=\log(2)/\log(1/\lambda)$ works after increasing $C$ also for distances at least $\delta/4$. The estimate uses only the continua through points of $K$.

Choose a finite cover of $K$ by $\rho$-balls with centers $x_i\in K$, radii $t_i$ arbitrarily small and $\sum_i t_i^{p'}$ arbitrarily small; this follows from the Hausdorff bound by moving centers to intersecting points of $K$, increasing radii by at most a constant factor, and taking a finite subcover. Compactness and injectivity give a positive minimum image separation of pairs with original distance at least $\delta/4$. Taking the radii smaller than this minimum, a continuum through $x_i$ contains $z_i$ with $\rho(x_i,z_i)=t_i$. Put $d_i=d(x_i,z_i)$; the inverse quasisymmetry bounds the original distances of points in the image ball by $C_0d_i$ for a fixed $C_0\ge1$. Choose
\[
  r_i=M^{-l_i},\qquad 16 C_0d_i\le r_i<16MC_0d_i,
\]
possible with $r_i<1/8$ since the inverse map is uniformly continuous. The original balls $U_i=B_d(x_i,r_i/8)$ cover $K$. By quasisymmetry at $x_i$ with comparison point $z_i$, and by \eqref{holder}, for each fixed $A>0$,
\begin{equation}\label{coverbounds}
 \diam_\rho(G\cap B_d(x_i,A r_i))\le C_A t_i,
 \qquad t_i\le C r_i^\beta.
\end{equation}
Here $C_A$ is uniform over the chosen balls, since $r_i/d_i<16MC_0$.

\subsection{Admissibility and removal of the normalization}
Take the live level-$l_i$ cube $Q_i$ containing the designated address of $x_i$. For $N\ge\max_i l_i$, in its window use the minimizing weight $u_i$ for the actual admissible pattern, from depth $N-l_i$ inputs, with cost at most $X_{N-l_i}(Q_i)$. Set $u=\max_i t_i u_i$, extending each weight by zero outside its window. We prove that there is a constant $c_0>0$ depending on the image and the sample but independent of the cover such that $u/c_0$ is admissible for sufficiently large $N$.

For an arbitrary test chain, all centers are in the union of the $U_i$ once $N$ is large. Use only balls actually met by the chain. Order them by decreasing $r_i$ and greedily select a set $I$ whose closed threefold grid windows are pairwise disjoint. Every unselected window meets a selected window of at least its side length; by the maximum-norm triangle inequality between grid centers and ball centers, every chain center in such an unselected ball is at distance at most $(1/8+1/2+3/2+3/2+1/2)r_i=(33/8)r_i<6r_i$ from a selected center $x_i$. For each selected ball start from a chain center in $U_i$ and go toward a center at distance at least $\delta/2$. Stop at the first displacement at least $\delta r_i$. For large $N$ the steps are smaller than $r_i/2$, so this subchain stays within the threefold window and its $u_i$ cost is at least one. The disjoint selected windows imply total $u$ cost at least $\sum_{i\in I}t_i$.

For each center pick a limit point of its fine cube. Consecutive chosen points have original distance at most $2M^{-N}$ and hence image distance at most $\omega(2M^{-N})$, where $\omega$ is the uniform continuity modulus of the image map. For large $N$ their original diameter is at least $\delta/2$, so the minimum image separation at that distance is a fixed positive number $a$. Assign each point to a selected ball of radius $8r_i$ containing it. Each assigned group has image diameter at most $C_8t_i$ by \eqref{coverbounds}. The label sequence along any subchain joins its endpoint labels in a finite graph, with an actual successive-point pair for every graph edge used. Erase loops in a label path between the labels of two points realizing the original diameter. The triangle inequality through these witnesses gives their image distance at most
\[
 C_8\sum_{i\in I}t_i+|I|\omega(2M^{-N}).
\]
With the cover fixed, the second term tends to zero uniformly over chains. Thus $\sum_{i\in I}t_i\ge a/(2C_8)$ for large $N$, which proves the claimed admissibility with $c_0=a/(2C_8)$.

Choose $j$ with $1/(j\beta)<p-p'$. On $\Omega_N$ the weight just constructed and \eqref{coverbounds} give
\[
 \frac{X_{N,S}}{D_N}
 \le c_0^{-p}K_j\sum_i t_i^p r_i^{-1/j}
 \le C' K_j\sum_i t_i^{p-1/(j\beta)}
 \le C' K_j\sum_i t_i^{p'} ,
\]
where all radii are taken at most one. The sample, the image $(G,\rho)$ and $j$ are fixed first; the cover is chosen with arbitrarily small $\sum_i t_i^{p'}$, and finally $N$ is taken sufficiently large depending on the cover. For a sample with $K$ empty the same limit holds because the fine modulus eventually vanishes. Since the patterns are finite, this proves $\mathbf1_{\Omega_N}X_N/D_N\to0$ almost surely. As $\Prob(\Omega_N^c)\le\xi$ for every $N$, and $\xi$ can be arbitrarily small, $X_N/D_N$ tends to zero in probability. The bounded $q$-th moments in \eqref{normmom} imply uniform integrability, hence $A_N/D_N\to0$. Were $D_N$ unbounded, infinitely many depths would set new records with $A_N/D_N=1$. Therefore $D_N$ is bounded, and $A_N\to0$ as asserted.

\section{Constructing random scales from the strict test}\label{sec:scales}
Assume that \eqref{certificate} holds for fixed $p,k$. Lump $k$ original levels into one generation, with $b=M^k$. We work on the entire aligned grid of potential nodes, using the independent inputs already specified.

\subsection{Local truncation and neighboring scales}
In each parent's window $a$ and for each $S\in\mathscr S$, obtain a minimizing weight for the $k$-level chains. Mark all its cells whose weight exceeds $1/T$. In the union of the lattice-radius-$T$ neighborhoods of these marked cells, set every retained cell weight to $1/T$; leave all others unchanged. Denote the resulting weights by $u_{a,S}$. A test chain has more than $T$ steps because its center diameter is at least $\delta b>T$ in fine-grid units. If it contains a marked cell, there is a consecutive segment of $T$ vertices containing that cell, all at grid distance at most $T$ from it, so the new weight sum is at least one. Otherwise its weights did not decrease. Hence admissibility is preserved, and
\[
 0\le u_{a,S}\le 1/T,\qquad
 \sum_z u_{a,S}(z)^p\le[1+(2T+1)^n]X_k(a).
\]
The cardinality bound follows because each originally marked cell had cost greater than $T^{-p}$ and its neighborhood has at most $(2T+1)^n$ cells. Use a fixed rule for selecting minimizers on the finitely many configurations, and extend by zero.

Write $Pz$ for the parent grid index of a child $z$ and define, at each generation,
\[
 w(z)=\max\left(\tau,\ 2\max_{\|a-Pz\|_\infty\le1,\ S\in\mathscr S}u_{a,S}(z)\right).
\]
Thus $\tau\le w(z)\le2/T$ and the entire weight collections of different generations are independent. Starting with $\pi_0=1$ on all unit cubes, recursively set
\begin{equation}\label{piscale}
 \pi_{j+1}(z)=\sup_y 2^{-\|z-y\|_\infty}\pi_j(Py)w(y).
\end{equation}
The same-layer comparability $\pi_j(x)\le2^{\|x-y\|_\infty}\pi_j(y)$ follows from the triangle inequality in the preceding supremum and holds initially. The parent lattice indices obey $\|Py-Pz\|_\infty\le1+\|y-z\|_\infty/b$ by coordinatewise flooring. Hence, using $b>8T$,
\begin{equation}\label{ratio}
 \tau\le w(z)\le \frac{\pi_{j+1}(z)}{\pi_j(Pz)}
 \le V(z):=2\max_{\|y-z\|_\infty\le b}
       2^{-\lfloor\|y-z\|_\infty/2\rfloor}w(y)
 \le 4/T<1.
\end{equation}
The lower bound uses $y=z$. The upper bound follows from
$2^{-d}\,2^{1+d/b}\le2\cdot 2^{-\lfloor d/2\rfloor}$. For $d>b$ the latter factor times $w(y)$ is at most $(4/T)2^{-\lfloor b/2\rfloor}<\tau$, whereas the maximum with $y=z$ is at least $2\tau$. Thus the supremum is finite and positive, and the bound uses only nearby weights.

For each parent $a$ we have
\begin{align}
 \E\sum_{Pz=a}w(z)^p
 &\le b^{-1}+C_1 A_k(p),\label{eq:w-exp}\\
 \E\sum_{Pz=a}V(z)^p
 &\le 2^p J_{n,p}\sum_{\|a'-a\|_\infty\le1}
                 \E\sum_{Py=a'}w(y)^p.\label{gamma}
\end{align}
Here $C_1=2^p3^n|\mathscr S|[1+(2T+1)^n]$. For the first bound, the constant floor contributes $b^n\tau^p=b^{-1}$; bound all maxima by the sum of the individual costs. For the second, a child index $y$ within lattice distance $b$ of $z$ has parent within lattice distance one of $Pz$, by flooring integer coordinates. Bound the maximum by the sum of its $p$-th powers; summing over $z$ for each $y$ costs at most $J_{n,p}$. In particular \eqref{certificate} makes the left side of \eqref{gamma} at most a fixed $\gamma<1$ uniformly over parents and generations. At generation $j$ the collection of $V$ for a parent uses only that generation's inputs within three parent-index steps: the $y$ in the maximum move at most one parent step, the choice of window center at most one more and the window itself at most one more. Two groups of parents at distance greater than six therefore use disjoint inputs throughout their descendant subtrees. Indeed at each later level the distance of their descendant grid indices is at least $b^t(D-1)+1$ when their original distance is $D$, which remains greater than six.

\subsection{A branching moment estimate}
We record the estimate for weights with bounded spatial dependence. In a full $b$-adic grid suppose nonnegative edge weights $W(v,u)$ are at most $\kappa<1$, have $\sup_v\E\sum_{u:\,Pu=v}W(v,u)\le\gamma<1$, and are independent between whole generations. Suppose further that any two groups of same-level parents whose grid-index distance exceeds a fixed $D$ use disjoint, independent future inputs in their respective descendant subtrees. Let $P(v,w)$ denote the product of edge weights along the path to a descendant $w$, with empty product one.

\begin{lemma}\label{branchmom}
 The descendant sum $Z_v=\sum_{w\succeq v}P(v,w)$ satisfies $\sup_v\E Z_v^q<\infty$ for every positive integer $q$. Almost surely, below any fixed root and for every $\epsilon>0$, $Z_v\le C_\epsilon e^{\epsilon|v|}$ simultaneously in all $v$.
\end{lemma}
\begin{proof}
For the sum $Z_v^{(h)}$ truncated at relative depth $h$, independence between generations gives $\E\sum_{|w|-|v|=t}P(v,w)\le\gamma^t$ by induction. The first moment is at most $(1-\gamma)^{-1}$.

Suppose that moments smaller than $q\ge2$ are uniformly bounded. For fixed integer $t$, decompose $Z_v^{(h)}=A+Y$, where $A$ is the contribution of relative depths $0,\ldots,t-1$ and
\[
 Y=\sum_{|w|-|v|=t,\,w\succeq v}P(v,w) Z_w^{(h-t)}.
\]
Here $h\ge t$, and $A$ is bounded by a constant depending only on $b,n,t$. The inequality $(A+Y)^q\le2Y^q+C_qA^q$ follows by considering whether $A/Y$ is smaller or larger than $2^{1/q}-1$, including $Y=0$ separately. Expand $Y^q$ over ordered $q$-tuples of depth-$t$ descendants. The first $t$ generations of path weights are jointly independent of all descendant factors.

Join two tuple positions when their descendant cubes are within lattice distance $D$. For a disconnected tuple, the descendant products of its components depend on mutually disjoint independent inputs. Each component has fewer than $q$ factors, so H\"older's inequality and the induction hypothesis bound its expected product. Discarding path weights (at most one), all such terms contribute at most a constant depending on $q,t,b,n,D$. For a connected tuple, fixing its first descendant gives at most $C(q,D,n)$ choices of the other descendants, since all are within grid distance $(q-1)D$. Put $M_q(h)=\sup_v\E(Z_v^{(h)})^q$. H\"older bounds the expected product of descendant factors by $M_q(h-t)$. Retain the first path factor and bound the remaining $q-1$ path factors by $\kappa^t$. The expected sum over the first paths is at most $\gamma^t$. Consequently
\[
 M_q(h)\le C(q,t)+2C(q,D,n)(\kappa^{q-1}\gamma)^t M_q(h-t).
\]
Choose $t$ so that the last coefficient is less than $1/2$. Iterating using the uniformly bounded initial depths $h<t$ proves the uniform moment bound; monotone convergence gives it for $Z_v$. Finally choose $q$ with $q\epsilon>n\log b$. The probability that some node below the root at depth $j$ has $Z_v>e^{\epsilon j}$ is at most $b^{nj} e^{-q\epsilon j}\sup_v\E Z_v^q$, a summable sequence. Borel--Cantelli, with a finite random constant for the exceptional levels, proves the assertion for this $\epsilon$. Intersecting along a sequence $\epsilon\downarrow0$ proves it for every positive $\epsilon$.
\end{proof}

Apply Lemma~\ref{branchmom} to $W(v,u)=V(u)^p$ with $\kappa=(4/T)^p$ and $D=6$ via \eqref{gamma}. Bounding the path products of $\pi$-ratios by the products of $V$ using \eqref{ratio}, we obtain almost surely
\begin{equation}\label{subtree}
 \sum_{u\succeq v}(\pi(u)/\pi(v))^p
 \le C_\epsilon e^{\epsilon |v|}\qquad(\epsilon>0)
\end{equation}
at every node below the unit root.

\section{The quasisymmetric chain metric}\label{sec:metric}
For each point of $F$ designate one infinite retained address, including points lying on boundaries. Let $h_j=b^{-j}$, $v_j(x)$ its depth-$j$ node and $a_j(x)=\pi_j(v_j(x))$. For distinct points $x,y$, their edge cost is $e(x,y)=\max(a_j(x),a_j(y))$ at the unique level $h_{j+1}<d(x,y)\le h_j$. Set $e(x,x)=0$ and let $\rho(x,y)$ be the infimum of total edge costs of all finite chains in $F$ joining $x$ to $y$.

\subsection{A crossing estimate}
For every $j$ and every point chain starting at $x$ and reaching original distance at least $h_j/4$, its total cost is at least $(\tau/2)a_j(x)$. We prove this for a fixed chain and all its contiguous subchains by descending induction in $j$, deleting consecutive repeated points. At sufficiently fine $j$ all its steps exceed $h_{j+1}/4$, so the first case below applies. At each step consider only the prefix up to the first exit from the open ball of radius $h_j/4$ about its initial point.

If any edge of this prefix has length at least $h_{j+1}/4$, then its cost level is no deeper than $j+1$, because $b>4$. Its starting point $y$ lies inside that ball, so its depth-$j$ cube index differs from that of $x$ by at most one in every coordinate. By monotone scales and same-level comparability, the edge costs at least $a_{j+1}(y)\ge\tau a_j(y)\ge(\tau/2)a_j(x)$.

Otherwise every step has length less than $h_{j+1}/4$. Greedily partition the prefix into complete segments by stopping at the first displacement at least $h_{j+1}/4$ from each successive segment's starting point. Each complete segment has displacement less than $h_{j+1}/2$; the final remainder has displacement less than $h_{j+1}/4$. All complete-segment starts $y_i$ lie inside the ball of radius $h_j/4$ about $x$, and the last one is at distance at least $h_j/4-3h_{j+1}/4$ from $x$, by the triangle inequality to the final point. There is a complete segment since the prefix exits the ball. The depth-$j+1$ grids of successive starts are adjacent or equal: their original distances are less than half a fine side, and taking centers incurs an error at most one fine side, so the integral grid-index distance is at most one. Their center diameter is at least
\[
 h_j/4-7h_{j+1}/4\ge\delta h_j .
\]
All their parent indices are in the window about $a=v_j(x)$. The actual parent pattern $S$ is admissible. Hence the local $u_{a,S}$ weights of these starting cubes sum to at least one. Repeated cubes are counted with multiplicity, as in the local test. By \eqref{piscale}, the definition of $w$ and same-layer comparability,
\[
 a_{j+1}(y_i)\ge 2\pi_j(v_j(y_i))u_{a,S}(v_{j+1}(y_i))
       \ge a_j(x) u_{a,S}(v_{j+1}(y_i)).
\]
Apply the inductive bound at depth $j+1$ to each complete segment and sum; their edge costs are disjoint. This gives total cost at least $(\tau/2)a_j(x)$ and proves the induction without any accumulating multiplicative loss.

\subsection{Quasisymmetry and stopping pieces}
For points at cost level $j$, the preceding crossing bound at $j+1$ and the direct edge bound give
\begin{equation}\label{metric}
 (\tau^2/2)a_j(x)\le\rho(x,y)\le4a_j(x).
\end{equation}
Indeed every connecting chain reaches distance greater than $h_{j+1}$ from $x$, so its cost is at least $(\tau/2)a_{j+1}(x)$. For the upper bound the depth-$j$ grid indices can differ by at most two (the boundary case of equality $d=h_j$ is allowed), giving $a_j(y)\le4a_j(x)$. Symmetry and the triangle inequality of the chain infimum, together with this positive lower bound, prove that $\rho$ is a metric.

Put $\sigma=4/T<1$. If the original distance ratio of two pairs based at $x$ is $t\le1$, the cost level for the shorter distance exceeds the other by at least $\log_b(1/t)-1$, and is not smaller. From \eqref{ratio} and \eqref{metric} the new ratio is at most $C t^{\log_b(1/\sigma)}$. If $t\ge1$, the shallower level differs from the deeper by at most $1+\log_b t$, so the new ratio is at most $C t^{\log_b(1/\tau)}$. A sufficiently large common constant $C$ yields a continuous increasing power-function control on the two intervals meeting at one; it vanishes at zero and tends to infinity. Also $a_j(x)\le\sigma^j$, so the identity to the new metric is continuous, and compactness gives the inverse continuity. It is thus a quasisymmetric map.

Divide $F$ by the specified addresses. The piece at node $v$ of depth $j$ has diameter at most $2\pi(v)$ (in fact its direct edges have cost at most $\pi(v)$), since distances within its original cube are at most $h_j$ and the scales decrease down each path. Stop each address at its first node with $\pi(v)\le R$, $0<R<1$. The stop depth is bounded uniformly for fixed $R$ by the contraction $\sigma$, and each stopped scale is greater than $\tau R$. To bound the number of stopped pieces meeting a $\rho$-ball of radius $R$, choose among them one of smallest original side $h_j$, and a point $x$ of this piece in the ball. For any other meeting point $y$, if the cost level is $i<j$, then
\[
 2R\ge\rho(x,y)\ge(\tau^2/2)a_i(x)
       \ge (\tau^3/2)\sigma^{-(j-i)}R.
\]
It follows that $j-i$ is at most a constant depending only on $\sigma,\tau$. If $i\ge j$ the original distance is at most $h_j$. Thus all meeting pieces have points in an original ball of radius $C h_j$ about $x$, and their original cubes have side at least $h_j$. These stop nodes are incomparable by ancestry and their source interiors are disjoint. From each cube choose a grid subcube of side $h_j$ containing its meeting point, with boundary choices made inside the respective cube. The subcubes have disjoint interiors and lie in an original ball of radius $(C+1)h_j$, so their number is uniformly bounded by volume comparison. This establishes the outer stopping bound even for very different source cube sizes.

Inside each meeting piece $v$, stop its descendants at scale at most $r/2$. If $v$ already meets this scale, one piece covers it. Otherwise the inner stop scales exceed $\tau r/2$ and their pieces have diameter at most $r$. By \eqref{subtree} the count is at most
\[
 C_\epsilon e^{\epsilon|v|}\bigl(2R/(\tau r)\bigr)^p.
\]
Since $0<R<1=\pi_0$, we have $|v|\ge1$, so the parent scale of $v$ satisfies $R<\pi(Pv)\le\sigma^{|v|-1}$, giving $|v|\le1+\log(1/R)/\log(1/\sigma)$. For a fixed $\alpha>0$, whenever $r\le R^{1+\alpha}$ we have $\log(1/R)\le\alpha^{-1}\log(R/r)$. Thus multiplication by the bounded number of outer pieces gives, for a constant independent of the ball and $r,R$,
\[
 N_r(B_\rho(x,R)\cap F)
 \le C'_{\epsilon,\alpha}(R/r)^{p+\epsilon/(\alpha\log(1/\sigma))}.
\]
For outer radii bounded below by a fixed positive constant, the root descendant estimate \eqref{subtree} directly gives a cover of the entire set by $O(r^{-p})$ pieces, with an adjusted constant for the finitely many coarse scales. As $\epsilon>0$ can be arbitrarily small simultaneously in \eqref{subtree}, this proves $\Qdim(F,\rho)\le p$. 

\section{The critical exponent, rates and examples}\label{sec:equiv}
\subsection{The equivalence and conformal dimensions}
If $p>c$, Section~\ref{sec:haus} proves $A_k(p)\to0$. This makes all the inequalities of \eqref{certificate} true for sufficiently large $k$: the power $\tau=b^{-(n+1)/p}$ tends to zero and dominates the exponentially small $2^{-\lfloor b/2\rfloor}$, while $b^{-1}$ and $A_k$ tend to zero. Conversely, for any $k$ passing \eqref{certificate}, the inequalities are strict and all terms are continuous functions of $p>0$ (including $A_k$ and $J_{n,p}$). Thus the same $k$ passes at some positive $p_*<p$. Sections~\ref{sec:scales}--\ref{sec:metric} give a quasisymmetric metric with quasi-Assouad dimension at most $p_*$ almost surely; since Hausdorff dimension is bounded by quasi-Assouad dimension, $c\le p_*<p$. This proves the equivalence in Theorem~\ref{critical}.

For every compact metric space, Hausdorff dimension is at most packing dimension, which is at most upper box dimension, and upper box dimension is at most quasi-Assouad dimension. The last inequality follows by covering the space by finitely many balls of a sufficiently small fixed radius and applying the all-ball estimates at arbitrarily small $r$. Likewise each intermediate dimension lies between Hausdorff and upper box dimensions by its defining size-constrained covers. For every regularized spectrum parameter $\theta\in(0,1)$, the allowed inner radii satisfy $r\le R^{1/\theta}$, so the corresponding dimension is at most quasi-Assouad dimension, and at least upper box dimension by the same fixed-radius covering argument. These bounds persist under conformal infima. Intersect the probability-one events for the constructed metrics for rational $p>c$. For any $s>c$, take rational $c<p<s$ and the metric from that event, whose dimensions are all at most $p<s$. This completes the proof of Theorem~\ref{main}.

\subsection{Multiplicative decay}
Fix an integer $t\ge1$ with $M^t\ge4/\delta$. Denote by $A'_k$ the same expected maximum with test diameter $\delta/2$ instead of $\delta$. For every $i\ge1$,
\[
 A'_{i+t}\le (3M^t)^n A_i .
\]
To see this, start a chain of diameter at least $\delta/2$ at one of its two far centers and follow the subchain to the other until displacement $\delta M^{-t}$ is first reached. With step at most $M^{-t}/2$, it stays in the threefold window of the coarse cube containing the starting center. The local rescaled chain has diameter at least $\delta$. The pointwise maximum of the zero-extended window weights is therefore admissible and its cost is bounded by the sum of their costs. There are at most $(3M^t)^n$ windows.

Set $k=i+t$. For each fixed root pattern take a minimizing coarse weight $u(Q)$ for diameter $\delta/2$ at depth $k$. A depth-$k+l$ test chain, projected to its depth-$k$ ancestors, has adjacent or equal indices and diameter at least $\delta-M^{-k}\ge\delta/2$. Between two far coarse centers erase repeated vertices to obtain a simple coarse subchain retaining these endpoints. Thus the sum of $u(Q)$ over the distinct coarse cubes visited by the fine chain is at least one. From a fine center in each visited coarse cube $Q$, follow the original fine chain toward a center at distance at least $\delta/2$, stopping when displacement first reaches $\delta M^{-k}$. The fine step is at most $M^{-k}/2$, so this segment is a local test chain in the window about $Q$. Let $v_Q$ be the local minimizing fine weight using that window's actual admissible pattern. It sums to at least one on the chosen segment. 

The combined fine weights $\sum_Q u(Q)v_Q$ are consequently admissible: their sum along the original chain bounds the sum over distinct visited $Q$ of $u(Q)$ from below. The bounded window overlap proves the cost bound
\[
 (3^n)^{\max(p-1,0)}\sum_Q u(Q)^p X_l(Q).
\]
Because $u(Q)$ depends only on the first $k$ generations, it is independent of each $X_l(Q)$, which depends only on deeper generations. Linearity of expectation applies even if the variables $X_l(Q)$ are correlated. Taking expectations for a fixed pattern, bounding the maximum over patterns by their sum and using the preceding bound on $A'_k$, yields
\begin{equation}\label{rate}
 A_{i+t+l}\le C A_i A_l,\qquad
 C=(3^n)^{\max(p-1,0)}|\mathscr S|(3M^t)^n.
\end{equation}
If $p>c$, there is $i\ge1$ with $CA_i<1$ by Section~\ref{sec:haus}. Iterate \eqref{rate} with this $i$ and the step $i+t$, in each of the finitely many residue classes starting at depths $1,\ldots,i+t$. It follows that $A_k\le C'e^{-a k}$ for some $a>0$. Conversely if $0<p\le c$, no $i$ can satisfy $CA_i<1$, for that would imply convergence to zero and violate the equivalence just proved. Hence $A_i\ge C^{-1}$ for all $i\ge1$. This completes Theorem~\ref{critical}.

\subsection{Deterministic digit choices}
\begin{corollary}\label{cor:deterministic}
If the same nonempty digit set is retained at each parent, then
$\CA F=\CH F$.
\end{corollary}
\begin{proof}
For any $p>c$, a sufficiently large $k$ passes \eqref{certificate}. In the deterministic model the expectations in \eqref{gamma} are actual sums, so every parent has $\sum_{Pu=v}V(u)^p\le\gamma<1$. Summing products over descendants by induction gives an everywhere deterministic bound $(1-\gamma)^{-1}$ in place of the right side of \eqref{subtree}. The inner stopping count then has no $e^{\epsilon|v|}$ factor and holds for all $0<r<R$, not only power-separated scales. Thus the constructed metric has full Assouad dimension at most $p$. Taking $p\downarrow c$ and using the opposite Hausdorff lower bound proves the result.
\end{proof}

\subsection{Positive conformal dimension with large original dimension}
\begin{proposition}\label{prop:positive-dim}
For every $n\ge2$ there exist random grid trees with conformal Hausdorff and full Assouad dimensions both one, whose original Hausdorff and upper box dimensions are arbitrarily close to $n$.
\end{proposition}
\begin{proof}
Let $M\ge16$ be even. Retain at every parent the row of digits $(i,0,\ldots,0)$, $0\le i<M$, and independently choose any random subset from the interior digits $\{2,4,\ldots,M-2\}^n$. The limit contains a line segment: all first-coordinate digit strings with the other coordinates zero are retained. Its quasisymmetric images therefore contain a nondegenerate continuum, of Hausdorff dimension at least one. Indeed the distance map to one endpoint of a compact connected set maps it onto a nontrivial interval and is $1$-Lipschitz. Thus $c\ge1$.

In any admissible window, a fine cube whose address first enters an extra interior digit lies in that extra cube, which is separated from all its retained siblings and the parent boundary by at least one child side in some coordinate. No chain of adjacent fine cubes can exit this extra cube: the closest possible fine-grid centers of cubes across the gap are more than one fine side apart. Its original diameter is at most $1/M<\delta$, so a test chain cannot meet it. Thus all test chains lie in the pure row cells of the window, at most $3^nM^k$ of which occur at depth $k$. Assign weight $8M^{-k}$ to these cells and zero elsewhere. A chain whose centers span $\delta$ must have at least $\delta M^k$ steps, so this is admissible. Consequently, pointwise at every window and for every realization,
\[
 X_k\le3^n8^p M^{(1-p)k}.
\]
For $p>1$ this tends to zero, and the same strict inequality used in \eqref{gamma} now bounds the actual local sums pointwise below one for large $k$. As in the deterministic corollary this gives full Assouad dimension at most $p$ in the constructed image; hence $\CA F=\CH F=1$.

Finally choose the extra set at each step uniformly among subsets of fixed size $h$, with $0<h<(M/2-1)^n$. Every node has $M+h$ children, so the count of depth-$k$ cubes gives upper box dimension at most $\log_M(M+h)$. Distribute mass equally along the retained addresses, assigning mass $(M+h)^{-k}$ to each depth-$k$ address cylinder, and push this measure to $F$. An original ball of radius $M^{-k}$ meets at most $4^n$ depth-$k$ closed grid cubes, so its mass is bounded by $4^n(M+h)^{-k}$. The estimate counts all intersecting cylinders, including those at their shared boundaries. For radii between consecutive grid scales this gives a constant times $r^{\log_M(M+h)}$. Summing this bound over any sufficiently small cover proves the opposite Hausdorff lower bound. Thus both original dimensions equal $\log_M(M+h)$, which tends to $n$ as even $M\to\infty$ with $h=\lfloor\tfrac12(M/2-1)^n\rfloor$.
\end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}